\documentclass[11pt,oneside]{article}
\usepackage[paperwidth=7.65in,paperheight=10in,textwidth=5.85in,textheight=8.05in,centering,headheight=15pt]{geometry}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor}
\definecolor{ink}{RGB}{22,64,85}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={David Ganz},pdftitle={Simultaneous boundary ranks in top Yoneda extensions with monomial symmetry}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\mm}{\mathfrak m}
\newcommand{\ext}{\operatorname{Ext}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\w}[1]{\bigwedge\nolimits^{#1}}
\newcommand{\card}[1]{\lvert #1\rvert}

\newcommand{\A}{\mathcal A}
\newcommand{\M}{\mathcal M}
\newcommand{\E}{\mathcal E}
\newcommand{\F}{\mathbb F}
\title{\bfseries\color{ink}Simultaneous boundary ranks in top Yoneda\\extensions with monomial symmetry}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $V$ have dimension $n\ge 2$ over a finite field $K$ of order at least four and characteristic $p$. Consider a finite-dimensional representative of a nonzero class in $\operatorname{Ext}^n_{\operatorname{Sym} V}(K,K)$. Suppose each determinant-one monomial substitution lifts to an automorphism of the sequence fixing both endpoints. We require no compatibility among the lifts.

We prove that the $i$th boundary image has dimension at least $\binom ni$. Equality can hold simultaneously at a prescribed set of indices precisely when, after adjoining $0$ and $n$, the successive gaps add without carries in base $p$. In particular at most $s_p(n)-1$ internal images can attain equality, where $s_p(n)$ is the base-$p$ digit sum. We also classify the possible sets of images killed by the augmentation ideal and identify the exterior power carried by each minimal image. Splicing finite truncations of the Koszul resolution realizes every permitted pattern with an action of the full special linear group.
\end{abstract}

\section{A rank problem for one exact sequence}\label{sec:intro}

Over a finite field of characteristic two with at least four elements, consider an extension of degree seven. Under the symmetry hypothesis below the third and fourth boundary images each have dimension at least $35$. Either one can have dimension $35$, but they cannot both have that dimension on the same sequence. In fact, if the third image has dimension $35$, some variable must act nontrivially on the fourth. The obstruction comes from the three gaps $3,1,3$ between the endpoints and the two specified indices.

Let $K=\F_q$ have characteristic $p$, let $V$ have ordered basis $x_1,\ldots,x_n$, and put $R=\Sym_K V$, $\mm=(V)$ and $K=R/\mm$ as an $R$-module. Throughout, $n\ge 2$. An extension is an exact sequence
\begin{equation}\label{eq:extension}
 0\longrightarrow K\xrightarrow{d_n}C_{n-1}
 \xrightarrow{d_{n-1}}\cdots\xrightarrow{d_1} C_0
 \xrightarrow{d_0} K\longrightarrow 0
\end{equation}
of $R$-modules of finite dimension over $K$. We write $C_n=C_{-1}=K$ and
\[
 B_i=\im d_i\quad(0\le i\le n).
\]
The two end images $B_0$ and $B_n$ are identified with $K$ using the endpoint maps. We assume the class of \eqref{eq:extension} in $\ext^n_R(K,K)$ is nonzero. No grading on the $C_i$ is assumed.

A substitution $g\in\GL(V)$ acts on $R$ via its action on the generators. A \emph{lift} of $g$ consists of invertible $K$-linear maps $F_i$ on the terms of \eqref{eq:extension}, commuting with its arrows and satisfying
\[
 F_i(rv)=g(r)F_i(v),\qquad F_n=F_{-1}=1 .
\]
Thus a lift acts on the given representative itself. We call the extension \emph{admissible} if every monomial matrix of determinant one in the chosen basis admits a lift. These matrices permute the coordinate lines. We allow an independent choice of lift for each matrix. The endpoint identities are natural since the comparison with the Koszul resolution forces a substitution admitting such a lift to have determinant one (Lemma~\ref{lem:comparison}).

For an extension $\E$ define two subsets of $\{0,\ldots,n\}$ by
\[
 \M(\E)=\{i : \dim_K B_i=\tbinom ni\},
 \qquad
 \A(\E)=\{i : \mm B_i=0\}.
\]
Both contain the endpoints. If $I=\{0=i_0<i_1<\cdots<i_r=n\}$, write $b_j=i_j-i_{j-1}$. The gaps of $I$ add \emph{without carries} if in each place the sum of the base-$p$ digits of the $b_j$ is at most $p-1$.

\begin{theorem}\label{thm:main}
Suppose $q\ge 4$. For every admissible extension,
\begin{equation}\label{eq:rank}
 \dim_K B_i\ge\binom ni,\qquad
 \dim_K C_j\ge\binom{n+1}{j+1}
 \quad(0\le i\le n,\ 0\le j<n).
\end{equation}
The possible pairs $(\M(\E),\A(\E))$ are exactly the pairs $(M,A)$ with
\begin{equation}\label{eq:sets}
 \{0,n\}\subseteq M\subseteq A\subseteq\{0,\ldots,n\}
 \quad\text{and the gaps of $A$ adding without carries.}
\end{equation}
Every such pair occurs with lifts forming an action of $\SL(V)$. In particular, equality in the first bound of \eqref{eq:rank} can be prescribed simultaneously at all indices of $I$ if and only if
\begin{equation}\label{eq:multinomial}
 p\nmid \binom{n}{b_1,\ldots,b_r}.
\end{equation}
\end{theorem}

The binomial bound is a uniform lower bound. At an index for which $p\mid\binom ni$ the bound cannot be attained even in isolation. We do not determine the least possible rank at those indices. Proposition~\ref{prop:exterior} below identifies a canonical copy of $\w i V$ in every $B_i$ killed by $\mm$. When $i\in\M(\E)$ this accounts for the whole space and determines the action of every lift there.

\begin{cor}\label{cor:size}
The maximum number of internal indices attaining the binomial bound is $s_p(n)-1$. The same maximum holds for the number of internal images killed by $\mm$. Furthermore,
\[
 \sum_{j=0}^{n-1}\dim_K C_j\ \ge\ 2^{n+1}-2 ,
\]
with equality possible exactly for $p>n$.
\end{cor}

\begin{proof}
In a sum without carries the digit sums of the summands add to $s_p(n)$. Each positive gap costs at least one. Taking the individual powers of $p$ occurring in the base-$p$ expansion of $n$, repeated according to the digits, attains $s_p(n)$ gaps. Exactness gives $\dim C_j=\dim B_j+\dim B_{j+1}$. Thus the bound on the sum follows from \eqref{eq:rank}, with equality precisely when all boundary bounds hold with equality. All gaps then equal one, and \eqref{eq:multinomial} becomes $p\nmid n!$.
\end{proof}

For the example at the start, $7=3+4$ adds without carries in base two, as does $7=4+3$. The sum $3+1+3$ has three units in its lowest place. In contrast $1+2+4$ realizes simultaneous equality at $1$ and $3$. When $n$ is a power of $p$, every internal image has nonzero action by $\mm$.

\subsection*{Relation to earlier work}

Yoneda's description of higher extensions \cite{Yoneda,StacksExt} separates the class from the exact sequence that represents it. In the present setting a class is simply a functional on $\w n V$. The action of $\SL(V)$ on that line is trivial. Even a sequence of two-dimensional intermediate terms can represent a nonzero class (Section~\ref{sec:size}). The size question therefore concerns the isomorphisms of one representative.

A related question asks whether a class with finite-length endpoints has \emph{any} representative of finite length. Coulembier \cite[Theorem 2.2.1]{Coulembier} proves extension fullness of an abelian category in its ind-completion. For a power-series ring a finite-length comparison and an application to a top Koszul operation appear in \cite[Section 10.3]{Sphere}. We show in Corollary~\ref{cor:completion} how the rank problem passes to that ring when the two endpoints are the residue field.

The binomial coefficients in \eqref{eq:rank} also occur in the Buchsbaum--Eisenbud--Horrocks problem for the Betti numbers of finite-length modules. Walker \cite{Walker} and VandeBogert and Walker \cite{VW} proved total rank bounds in this setting. VandeBogert's recent work \cite[Theorem A]{Van} treats differential modules with a finite projective flag over regular domains in characteristic two. In those results the ranks are ranks of projectives, or sums of such ranks. Here the exact complex has zero homology and its terms are finite-dimensional over the ground field. We measure the dimensions of its boundary images. In another direction, Eisenbud, Fl{\o}ystad and Weyman \cite{EFW} construct equivariant pure free resolutions in characteristic zero. In our problem the ranks must first be bounded with only individual lifts available.

Our proof uses the exterior multiplication in the Koszul dual of a polynomial ring. For the general relation between the comultiplication on a resolution and multiplication in the Koszul dual see Buchweitz, Green, Snashall and Solberg \cite[Section 3]{BGSS}. We give the chain formula to fix the signs. The arithmetic in \eqref{eq:multinomial} is the classical carry rule of Kummer \cite{Kummer} in its multinomial form \cite[Lemma 5]{Bergman}. The point is to force this coefficient in an \emph{arbitrary} admissible representative. First we extract a simultaneous diagonal action and use its weights to show that rank equality forces annihilation by $\mm$. Then we show that cutting at any collection of annihilated images gives a sum of equal signed terms. Finally we construct representatives in which the specified cuts, and only those cuts, have the required properties.

\section{The class and the diagonal action}\label{sec:diagonal}

We use the Koszul resolution of $K$ over $R$ with
\[
 P_a=R\otimes_K\w a V,\qquad
 \partial_a(1\otimes v_1\wedge\cdots\wedge v_a)
 =\sum_{h=1}^a(-1)^{h-1}v_h\otimes
 v_1\wedge\cdots\widehat{v_h}\cdots\wedge v_a .
\]
The augmentation is $\partial_0:P_0\to K$. In the given basis this is the tensor product over $K$ of the one-variable resolutions by multiplication by $x_j$. Each has homology $K$ in degree zero only. Splitting the vector space complexes into their homology and contractible pairs proves exactness after augmentation. See also \cite{StacksKoszul}.

\begin{lemma}\label{lem:comparison}
Given \eqref{eq:extension}, there are $R$-linear maps $\phi_a:P_a\to C_a$ lifting the identity on $K$ and satisfying
\[
 d_a\phi_a=\phi_{a-1}\partial_a,\qquad \phi_{-1}=1 .
\]
The functional $\omega:\w n V\to K$ obtained by restricting $\phi_n$ to the generators is independent of all choices. It is nonzero precisely when the extension class is nonzero. If the class is nonzero and a chain isomorphism over a substitution $g$ acts by $a$ at the left endpoint and $b$ at the right, then $a=b\det g$.
\end{lemma}

\begin{proof}
At each stage the right side maps into $\im d_a$ by the preceding equation and exactness. Lift through $d_a$ by freeness. For two choices $\phi,\phi'$ their difference $\delta$ has zero right endpoint. Starting with $h_{-1}=0$, successively lift
\[
 \delta_a-h_{a-1}\partial_a=d_{a+1}h_a
 \quad(0\le a<n).
\]
Indeed the left side maps to zero under $d_a$. At the last step injectivity of $d_n$ yields $\delta_n=h_{n-1}\partial_n=0$, since $\partial_n$ has coefficients in $\mm$ and $h_{n-1}$ takes values in $K$.

For clarity about the class, break the sequence into the short exact sequences $0\to B_{j+1}\to C_j\to B_j\to0$. In $\Hom_R(P_\bullet,-)$ the connecting map takes a cocycle with values in $B_j$, lifts it into $C_j$, and composes with the next differential. Starting with the identity of $K$ gives just the displayed recursion. Successive connecting maps compute the Yoneda splice of these short extensions \cite{StacksExt}. We use the cochain convention of precomposing by $\partial$ throughout. The last cocycle is $\phi_n$ after identifying $B_n$ with $K$. The cochain differentials with target $K$ vanish, proving the assertion.

On $P_j$ the natural substitution acts by $g$ on $R$ and $\w j g$ on the generators. Compose $\phi$ with the inverse of this substitution on the source and with the given chain isomorphism on the target. The result is an $R$-linear comparison lifting $b$, as is $b\phi$. Their top functionals give $a(\det g)^{-1}\omega=b\omega$.
\end{proof}

\subsection{Retaining one summand}

Let $G$ be the group of determinant-one monomial substitutions and $D$ its diagonal subgroup. The group $G$ may have order divisible by $p$. We need a common action only for $D$, together with lifts inducing the permutations of its coordinates.

\begin{lemma}\label{lem:summand}
An admissible extension has an indecomposable direct summand $E$ as a complex containing both endpoints. It still represents the same nonzero class and admits lifts of all $g\in G$. On $E$ the group of lifts of the identity fixing both endpoints is a finite $p$-group.
\end{lemma}

\begin{proof}
Decompose the complex, including the endpoints, until all summands are indecomposable. Each proper splitting reduces total dimension and each summand is exact. If the endpoints belonged to different summands, projection to the one containing the right endpoint would give a chain endomorphism inducing the identity on the right and zero on the left. Composing the comparison in Lemma~\ref{lem:comparison} with this endomorphism would force $\omega=0$. Thus one summand $E$ contains both endpoints, and projection of the comparison preserves $\omega$.

For any $R$-linear chain endomorphism $T$ of $E$, the kernel and image of a sufficiently large power give a direct sum of complexes. In fact both sequences of subspaces stabilize in every degree, so the intersection is zero by stabilization of the kernels, and the dimensions add to the full dimension. This is the Fitting decomposition. Hence $T$ is invertible if it fixes an endpoint, and nilpotent if it kills one.

Write $\iota,\pi$ for inclusion and projection of $E$. If $F$ lifts $g$ on the original sequence, the maps $\pi F\iota$ and $\pi F^{-1}\iota$ are over $g$ and $g^{-1}$. Their two composites are $R$-linear and fix the endpoints. Both composites are therefore invertible, so $\pi F\iota$ is an isomorphism. Finally, for a lift $U$ of the identity the endomorphism $U-1$ is nilpotent. Thus $U^{p^a}=1$ for $p^a$ sufficiently large. The group is finite since $K$ is finite, and Cauchy's theorem proves the assertion.
\end{proof}

\begin{lemma}\label{lem:torus}
The diagonal group $D$ has lifts forming a group $\widetilde D$ on $E$. Every permutation of the $n$ coordinates is induced on $\widetilde D$ by conjugation by some lift on $E$.
\end{lemma}

\begin{proof}
Let $\Gamma$ be the group of pairs $(g,F)$ with $g\in G$ and $F$ a lift on $E$. Its projection onto $G$ is surjective with kernel $N$ a $p$-group. In the preimage of $D$ we need a complement to $N$ and conjugacy of all complements by $N$. This is the coprime case of Schur--Zassenhaus \cite{Conrad}. We give the argument since conjugacy matters here.

Induct on $\card N$. For $N=1$ there is nothing to prove. Otherwise the elements of the center of $N$ killed by the $p$th power form a nontrivial characteristic elementary abelian subgroup $U$. Induction in the quotient by $U$ supplies a complement there. Its preimage is an extension of $D$ by $U$. Write $U$ additively. For a section $s$ let
\[
 s(d)s(e)=c(d,e)s(de).
\]
Conjugation gives an action of $D$ on $U$ since $U$ is abelian. Associativity gives
\[
 c(d,e)+c(de,f)=d\,c(e,f)+c(d,ef).
\]
As $\card D=(q-1)^{n-1}$ is prime to $p$, we may average over $f$. Put $a(d)=\card D^{-1}\sum_f c(d,f)$. Then
$c(d,e)=a(d)+d\,a(e)-a(de)$, so $(-a(d))s(d)$ is a splitting. Two splittings have pointwise difference $b$ in $U$ with $b(de)=b(d)+d\,b(e)$. Averaging over $e$ gives $b(d)=b_0-d\,b_0$ for the average $b_0$. This is conjugation by $b_0$. For two complements in the original group, first conjugate their images to agree modulo $U$ by induction, then apply this last argument in the common preimage.

Choose a complement $\widetilde D$. A permutation matrix corrected by a diagonal sign has determinant one and acts on $D$ by the prescribed permutation. Any lift conjugates $\widetilde D$ to another complement because $D$ is normal in $G$. Multiplying the lift by a suitable element of $N$ gives the desired normalizer.
\end{proof}

\section{Weights and equality}\label{sec:weights}

\begin{prop}\label{prop:weights}
For $q\ge4$, the bounds \eqref{eq:rank} hold and $\M(\E)\subseteq\A(\E)$.
\end{prop}

\begin{proof}
Work first in $E$ from Lemma~\ref{lem:summand}. The diagonal operators commute and each satisfies $X^{q-1}=1$, a split separable equation over $K$. Thus every term and every image decomposes into simultaneous weight spaces.

In Lemma~\ref{lem:comparison} choose the maps $\phi_i$ successively equivariant for $\widetilde D$. At step $i$ average the conjugates of an $R$-linear lifting using the natural substitutions on $P_i$ and the lifted action on $E_i$. Each conjugate is $R$-linear, and each lifts the same boundary by the preceding equivariance. Whenever that boundary is zero choose the zero lifting. In fact
\[
 d_i\phi_i\ne0\qquad(0\le i\le n),
\]
since a first zero would give only zero liftings from then on, contrary to $\omega\ne0$.

For $S=\{j_1<\cdots<j_i\}$ write $x_S=x_{j_1}\wedge\cdots\wedge x_{j_i}$. Some $1\otimes x_S$ has nonzero image under $d_i\phi_i$. Its weight is
\[
 \lambda_S(t)=\prod_{j\in S}t_j,\qquad
 t=\operatorname{diag}(t_1,\ldots,t_n)\in D .
\]
Lemma~\ref{lem:torus} carries this weight to every $i$-subset weight. Distinct $i$-subsets $S,T$ give distinct weights. Take $a\in S\setminus T$, $b\in T\setminus S$ and put $t_a=z,\ t_b=z^{-1}$ with the remaining entries one. Since $q\ge4$, some $z$ has $z^2\ne1$. This gives the boundary bound for $E$ and hence for the original extension. Exactness gives the term bound by Pascal's identity.

Suppose now that an internal $B_i$ in the original extension has dimension $\binom ni$. The entire image is then in $E$, and each of the indicated weight spaces has dimension one. Multiplication by $x_j$ sends weight $\lambda_S$ to weight $\lambda_S t_j$. If the latter equals $\lambda_T$, the entries of
\begin{equation}\label{eq:weights}
 \mathbf 1_S+e_j-\mathbf 1_T
\end{equation}
must all be congruent modulo $q-1$, by testing diagonals supported in two positions. Here $\mathbf 1_S$ denotes the incidence vector and $e_j$ the $j$th coordinate vector. The entries lie between $-1$ and $2$ and sum to one. For $q\ge5$ they would have to be equal as integers, impossible since $n\ge2$.

For $q=4$, unequal entries must be $-1$ and $2$. At most one entry can be $2$, and their sum forces $n=2$, $i=1$. In this case $x_1$ can only send the first weight line to the second, and $x_2$ the second to the first. By the normalizing lift of the swap these two arrows vanish together or both are nonzero. If both were nonzero, $x_2x_1$ would be nonzero on the first line and $x_1x_2$ zero there. As the variables commute, both arrows vanish. This proves $\mm B_i=0$ in every case. The endpoints already have this property.
\end{proof}

\section{Splicing at images killed by the augmentation ideal}\label{sec:splice}

In this section we can work with the original sequence. For the divisibility argument the size restriction $q\ge4$ is unnecessary. Assume
\[
 0=i_0<i_1<\cdots<i_r=n,\qquad
 W_j=B_{i_j},\qquad \mm W_j=0 .
\]
Cutting the sequence at these images gives successive extensions of $W_{j-1}$ by $W_j$ of length $b_j=i_j-i_{j-1}$. The terms between the endpoints of segment $j$ are $C_{i_j-1},\ldots,C_{i_{j-1}}$. At an internal join the old differential factors through the common image by a surjection followed by an injection.

Resolve a module $U$ killed by $\mm$ by $P_\bullet\otimes_K U$, where $R$ acts on $P_\bullet$ only. For any $W$ killed by $\mm$, applying $\Hom_R(-,W)$ gives zero differentials, hence
\[
 \ext^b_R(U,W)=\Hom_K(\w b V\otimes U,W).
\]
As in Lemma~\ref{lem:comparison}, the comparison for segment $j$ gives a canonical map
\begin{equation}\label{eq:alpha}
 \alpha_j:\w{b_j} V\otimes W_{j-1}\longrightarrow W_j .
\end{equation}
If $F$ is a lift of $g$, let $F_{W_j}$ denote its map on $W_j$. Comparing after substitution just as in Lemma~\ref{lem:comparison} gives
\begin{equation}\label{eq:equiv}
 \alpha_j((\w{b_j}g)z\otimes F_{W_{j-1}}u)
 = F_{W_j}\alpha_j(z\otimes u).
\end{equation}
This equation holds for each lift separately.

\subsection{The signed sum}

Take an ordered partition $S=(S_1,\ldots,S_r)$ of $\{1,\ldots,n\}$ with $\card{S_j}=b_j$. Define
\[
 u_0(S)=1,\qquad
 u_j(S)=\alpha_j\big(x_{S_j}\otimes u_{j-1}(S)\big).
\]
Let $\epsilon(S)$ be the sign of the concatenation of the increasing lists
$S_r,S_{r-1},\ldots,S_1$ in this order. We use $W_r=K$ at the last step.

\begin{lemma}\label{lem:shuffle}
In the comparison convention of Lemma~\ref{lem:comparison},
\[
 \omega(x_1\wedge\cdots\wedge x_n)
    =\sum_S\epsilon(S)u_r(S).
\]
\end{lemma}

\begin{proof}
For a segment of length $b$ with map $\alpha:\w b V\otimes U\to W$, define $R$-linear maps
$D_a:P_{a+b}\otimes U\to P_a\otimes W$ for $a\ge0$ by the rule
\[
 (1\otimes v_1\wedge\cdots\wedge v_{a+b})\otimes u
 \longmapsto
 \sum_{I,J}\sgn(I,J)(1\otimes v_I)\otimes\alpha(v_J\otimes u).
\]
The sum is over complementary increasing lists of positions of sizes $a,b$ and $\sgn(I,J)$ is the sign of their concatenation. The expression is alternating. In particular, for two equal vectors in different lists the interchanged terms cancel, and terms with both in one list vanish.

For $a>0$ one has $\partial_a D_a=D_{a-1}\partial_{a+b}$, suppressing identity tensor factors. Indeed, for a deleted position of $I$ both signs are the sign of moving that position first, followed by the rest of $I$ and then $J$. At $a=0$ the augmentation of $D_0$ is the segment's comparison cocycle.

To see how this continues the comparison, let $\psi_a:P_a\otimes W\to C'_a$ be the comparison for the following segment with right endpoint $W$. Use $\psi_a D_a$ in degree $b+a$ of the splice. At $a=0$ the spliced differential first projects to $W$ and then includes $W$ in the preceding segment. The augmentation identity gives exactly the required boundary there. In higher degrees the differential identity gives the comparison equation. Iterating this procedure selects $S_1$ at the right of the wedge, then $S_2$ at the right of what remains, and so on. The product of the shuffle signs is $\epsilon(S)$.
\end{proof}

\begin{prop}\label{prop:carry}
For any admissible extension and any $I\subseteq\A(\E)$ containing $0,n$, the gaps of $I$ add without carries.
\end{prop}

\begin{proof}
For partitions $S,T$ as above let $\sigma$ take each increasing list $S_j$ in order to $T_j$. Then $\sgn(\sigma)=\epsilon(T)/\epsilon(S)$. Choose nonzero scalars $a_h$ with product $\sgn(\sigma)^{-1}$ and set
$g x_h=a_h x_{\sigma(h)}$. This substitution has determinant one. Choose one lift on the whole sequence. Applying \eqref{eq:equiv} in order, the maps at all the interior joins cancel, leaving
\[
 u_r(S)=\Big(\prod_h a_h\Big)u_r(T).
\]
Hence $\epsilon(S)u_r(S)=\epsilon(T)u_r(T)$. This also holds in characteristic two. Lemma~\ref{lem:shuffle} expresses the nonzero top value as a sum of $\binom{n}{b_1,\ldots,b_r}$ equal terms. The number of terms must be prime to $p$.

For completeness, count the multiples of each power of $p$ in a factorial. Writing the integer in base $p$ gives
\[
 v_p(m!)=\sum_{h\ge1}\left\lfloor m/p^h\right\rfloor
        =\frac{m-s_p(m)}{p-1}.
\]
Thus the multinomial valuation equals
$(\sum_j s_p(b_j)-s_p(n))/(p-1)$. Replacing $p$ copies of a power of $p$ by one copy of the next reduces the digit sum by $p-1$. Repeating until the digits are normalized shows that valuation zero is exactly the asserted condition.
\end{proof}

\subsection{A canonical exterior power at each such image}

\begin{prop}\label{prop:exterior}
Suppose $q\ge4$ and $\mm B_i=0$ for an internal image of an admissible extension. The comparison of the right segment defines a canonical split injection
\[
 \beta_i:\w i V\longrightarrow B_i
\]
with a retraction commuting with every lift, where a lift of $g$ acts on $\w i V$ by $\w i g$. In particular, at equality in \eqref{eq:rank} every lift has the same prescribed action on $B_i$ in these coordinates.
\end{prop}

\begin{proof}
For the two segments at $i$, take $\beta_i(z)=\alpha_1(z\otimes1)$ and define $\gamma_i:B_i\to\w i V$ by
\[
 \omega(z\wedge\gamma_i(u))=\alpha_2(z\otimes u)
 \qquad(z\in\w{n-i}V).
\]
The exterior pairing is perfect, as seen on complementary basis subsets. Since $\det g=1$, equation \eqref{eq:equiv} shows that $\beta_i$ and $\gamma_i$ intertwine every lift with its corresponding exterior action. Consequently $\gamma_i\beta_i$ commutes with all determinant-one monomial matrices acting on $\w i V$. The distinct diagonal weights force it to be diagonal in the subset basis. Permutations with a sign correction act transitively on the lines of this basis, so it is $c$ times the identity.

For each ordered partition $(S_1,S_2)$ of sizes $i,n-i$, the summand in Lemma~\ref{lem:shuffle} is therefore
\[
 \epsilon(S)\omega(x_{S_2}\wedge c x_{S_1})
       =c\,\omega(x_1\wedge\cdots\wedge x_n).
\]
It follows that $\binom ni c=1$ in $K$, and $\binom ni\gamma_i$ is the required retraction. At equality, Proposition~\ref{prop:weights} gives $\mm B_i=0$, and $\beta_i$ is bijective.
\end{proof}

\section{Realizing the exact pattern}\label{sec:construct}

We construct segments with exterior multiplication as their comparison maps. We keep track of the unmarked images to distinguish prescribed equality from accidental equality elsewhere.

\begin{lemma}\label{lem:truncate}
For each $1\le b\le n$ there is a finite-dimensional length-$b$ extension of $K$ by $\w b V$, both killed by $\mm$, with comparison map the identity on $\w b V$. The extension carries the natural substitutions by $\GL(V)$. Every internal boundary image has nonzero action by $\mm$.
\end{lemma}

\begin{proof}
Give $P_a$ total degree equal to polynomial degree plus $a$. The differentials preserve total degree. Quotient the augmented resolution by the sum of its components of degrees greater than $b$. This sum is an $R$-subcomplex since multiplication cannot lower degree. The quotient is exact since each homogeneous complex is exact over $K$. Its nonzero terms before the right endpoint are
\[
 T_a^{(b)}=\bigoplus_{h=0}^{b-a}\Sym^h V\otimes\w a V
       \quad(0\le a\le b).
\]
The left term is $\w b V$ killed by $\mm$. The quotient comparison is the identity on the top generators. Every substitution preserves the construction.

For $1\le a<b$, the boundary of $1\otimes x_1\wedge\cdots\wedge x_a$ is nonzero of total degree $a$. Multiplication by $x_1$ gives a nonzero element of the free module $P_{a-1}$ of total degree $a+1\le b$, so it survives in the quotient. This element is in $\mm$ times the internal image.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Necessity follows from Propositions~\ref{prop:weights} and \ref{prop:carry}. Conversely write $A=\{0=i_0<\cdots<i_r=n\}$ with gaps adding without carries. Put $W_j=\w{i_j}V$. For segment $j$ take Lemma~\ref{lem:truncate} for $b_j$, tensor over $K$ with $W_{j-1}$, and let $R$ act on the first factor. Push out the left endpoint by the exterior product
\begin{equation}\label{eq:wedge}
 \w{b_j}V\otimes W_{j-1}\longrightarrow W_j,
 \qquad z\otimes u\longmapsto z\wedge u .
\end{equation}

In detail, for old injection $\iota:D'\to C'$ and endpoint map $m:D'\to W_j$, the new adjacent term is
\[
 (C'\oplus W_j)/\{(\iota(v),-m(v)):v\in D'\}.
\]
The map from $W_j$ is injective and the quotient by its image is $C'/\iota(D')$. Thus exactness holds. The natural map from the old extension induces $m$ on the left, so composing the old comparison with it gives \eqref{eq:wedge} as the new comparison map. Only the left endpoint and its adjacent term changed. The image of the arrow out of that adjacent term is unchanged in the following term. Thus every internal image of the segment still has nonzero action by $\mm$, by Lemma~\ref{lem:truncate} and $W_{j-1}\ne0$.

Splice the segments along $W_j$ and choose a volume $\nu:\w n V\to K$ to identify the last endpoint. Each join is a surjection onto $W_j$ followed by an injection, so the image there is $W_j$ with its trivial $\mm$-action and dimension $\binom{n}{i_j}$. Exactness follows at each join from these factorizations. Every operation respects the action of $\SL(V)$, which preserves $\nu$. Lemma~\ref{lem:shuffle} gives
\[
 \omega(x_1\wedge\cdots\wedge x_n)
   =\binom{n}{b_1,\ldots,b_r}
       \nu(x_1\wedge\cdots\wedge x_n)\ne0 ,
\]
because the wedge in reverse block order contributes a second factor $\epsilon(S)$. The construction is admissible. It has $\A(\E)=A$ by the check of the internal images. Since $\M(\E)\subseteq\A(\E)$, it also has $\M(\E)=A$.

Finally, for each $i\in A\setminus M$, add a direct summand consisting only of the identity $K\to K$ in degrees $i,i-1$, with the trivial action. These two degrees are internal terms of the sequence. This summand raises $\dim B_i$ by one without changing any other boundary image or any annihilation condition. Projection onto the old extension is the identity at the endpoints, so the class is unchanged. This realizes the pair $(M,A)$.

For simultaneous equality on $I$, necessity follows by taking $I\subseteq\A(\E)$ in Proposition~\ref{prop:carry}. In the reverse direction take $M=A=I$ and use the valuation calculation there.
\end{proof}

\begin{cor}\label{cor:completion}
Theorem~\ref{thm:main} and Corollary~\ref{cor:size} hold over $K[[x_1,\ldots,x_n]]$ with finite-length terms and lifts of the same linear substitutions.
\end{cor}

\begin{proof}
Write $\widehat R$ for this ring. Its finite-length modules are finite-dimensional over $K$, since all composition factors are $K$. The Koszul complex over $\widehat R$ again resolves $K$. Indeed, adjoining one more variable to the list of Koszul generators takes the mapping cone of multiplication by that variable on the previous complex. On the quotient by the earlier variables the new variable is injective by uniqueness of power-series coefficients. The homology sequence of the cone therefore gives the next quotient in degree zero only, proving the claim by induction.

Restrict a given exact sequence to $R$. Composing the comparison over $\widehat R$ with the inclusion of the polynomial Koszul complex gives the same top functional. Thus nonvanishing, the lifts and the two sets of indices persist under restriction. Conversely, the terms constructed in Section~\ref{sec:construct} are killed by $\mm^{n+1}$, as follows from the degree bounds before pushout and the trivial action on added summands. The two rings have identical quotients by this power of the augmentation ideal, compatibly with the substitutions. The same sequences therefore give the required realizations over $\widehat R$, with nonvanishing checked by the same comparison.
\end{proof}

\section{Size and nilpotence of the terms}\label{sec:size}

Two simple comparisons explain the dependence of the theorem on the chosen model. Dropping the lifts allows total intermediate dimension $2n$. Retaining the lifts but imposing $\mm^2 C_i=0$ can preclude a nonzero class altogether, regardless of dimensions.

\subsection{Small representatives without the lifting condition}

For $0\le i<n$ take $C_i=K e_i\oplus K f_i$. Among the products of the variables with these basis vectors, the only nonzero one in $C_i$ is $x_{i+1}e_i=f_i$. Send $e_0$ to $1$ under $d_0$, send $e_i$ to $f_{i-1}$ for $i>0$, and send every $f_i$ to zero. The map $d_n$ sends $1$ to $f_{n-1}$. These maps are $R$-linear and have successive kernels and images equal.

In the comparison send the generator indexed by $\{1,\ldots,i\}$ to $(-1)^{i(i-1)/2}e_i$ and all other $i$-subset generators to zero for $0\le i<n$. At step $i>0$ only the boundary term deleting $x_i$ from the initial list of length $i$ can contribute, since only $x_i$ acts nontrivially on $e_{i-1}$. Its sign is $(-1)^{i-1}$. At the top the same recursion gives $(-1)^{n(n-1)/2}$, which is nonzero. This sequence has the smallest possible sum of intermediate dimensions without the lifting requirement. Indeed every boundary image must be nonzero, since if $d_i=0$ one can choose the comparison to vanish from degree $i$ onwards, contradicting Lemma~\ref{lem:comparison}. Exactness then gives $\dim C_j\ge2$.

\subsection{Square-zero action}

\begin{prop}\label{prop:squarezero}
Over any finite field of characteristic $p$, an admissible extension with $\mm^2 C_j=0$ for all $j$ exists exactly when $p>n$.
\end{prop}

\begin{proof}
If $p>n$, take all gaps equal to one in Section~\ref{sec:construct}. Each segment uses total degree at most one, so $\mm^2$ acts by zero. The top scalar is $n!$ times a nonzero volume value. This construction itself does not require $q\ge4$.

Conversely let $S=R/\mm^2=K\oplus V$. Under the hypothesis we have an extension of $S$-modules. A free $S$-resolution of $K$ has terms $S\otimes V^{\otimes a}$ and differential
\[
 s\otimes v_1\otimes\cdots\otimes v_a
   \longmapsto sv_1\otimes v_2\otimes\cdots\otimes v_a .
\]
The summand with first factor in $V$ is the kernel and equals the image from the next term. Applying the comparison construction over $S$ gives a multilinear form $\beta$ on $V^{\otimes n}$. Uniqueness follows by the homotopy argument in Lemma~\ref{lem:comparison}, since the boundary coefficients lie in the augmentation ideal of $S$. Each lifted substitution acts on resolution generators by its tensor powers, so $\beta$ is invariant under all determinant-one monomial matrices.

There is a chain map over $R$ from the Koszul resolution to this resolution, reducing coefficients modulo $\mm^2$ and sending each wedge to the signed sum of the corresponding permuted tensors. Grouping permutations by first position gives the differential identity. Composing with the comparison over $S$ therefore computes the class over $R$ as
\[
 \omega(x_1\wedge\cdots\wedge x_n)=
 \sum_{\sigma\in\mathfrak S_n}\sgn(\sigma)
      \beta(x_{\sigma(1)}\otimes\cdots\otimes x_{\sigma(n)}).
\]
If $p\le n$, a $p$-cycle on the variables has determinant one in $K$, including when $p=2$. It acts freely by left multiplication on the permutations in the sum. Invariance and the sign give $p$ equal signed terms in each orbit. The sum vanishes, a contradiction.
\end{proof}

\subsection{Explicit upper bounds with symmetry}

For a single segment of length $n$, Lemma~\ref{lem:truncate} gives a sequence with compatible special linear lifts in every characteristic. Its intermediate dimension in degree $i$ is
\[
 \binom ni\binom{2n-i}{n},
\]
since the polynomial degree is at most $n-i$. The total is bounded by $2^n\binom{2n}n\le8^n$.

For monomial substitutions a smaller construction is available. Give $x_i$ and its wedge generator the same multidegree, the $i$th coordinate vector. In the augmented Koszul complex quotient by the sum of all multidegrees having a coordinate at least two. This is an $R$-subcomplex, and exactness of the quotient follows degree by degree. Monomial substitutions preserve the discarded set. The left endpoint is still $\w n V$, and the comparison at the top is still the identity. In degree $i$ one chooses an $i$-subset for the wedge and any subset of its complement for the polynomial, so the sum of intermediate dimensions is
\[
 \sum_{i=0}^{n-1}\binom ni 2^{n-i}=3^n-1 .
\]
Thus in small characteristic there remains a quantitative question even after the simultaneous equality cases have been classified. What is the minimum total dimension when the lower bound of Corollary~\ref{cor:size} is unattainable, and does it change if compatible special linear lifts are required?

\end{document}